\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx}

\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Periodic approximation of the boundary of the Feinberg--Zee spectrum},
  pdfauthor={Yiheng Fang}
}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\DeclareMathOperator{\inte}{int}

\title{Periodic approximation of the boundary of the Feinberg--Zee spectrum}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
Periodic models are a natural source of spectral approximants for
non-self-adjoint lattice operators. For the Feinberg--Zee random hopping
operator, let $\Sigma$ denote the almost-sure spectrum and let $P$ be the
closure of the union of the spectra of all periodic sign sequences. We
prove that every connected component of $\C\setminus P$ lies entirely in
$\Sigma$ or entirely in its resolvent set. The unbounded component lies
in the resolvent. Consequently, every boundary point of $\Sigma$ is a
limit of exact periodic spectral points. The component dichotomy also
implies that $\Sigma$ is the closure of its interior, resolving a
conjecture of Chandler-Wilde and Hagger. The proof characterizes the
resolvent by a positive lower bound on the normalized logarithms of
periodic transfer spectral radii. Off $P$, these logarithms are positive
harmonic functions, and a Harnack comparison uniform in the period
propagates the lower bound throughout each component.
\end{abstract}

\vspace{4pt}
{\small
\noindent\textbf{Keywords:} Feinberg--Zee random hopping model, non-self-adjoint spectrum, periodic approximation, transfer matrices, lower spectral radius
}

\section{Introduction}

Periodic comparison operators provide explicit spectral data for
lattice models with disordered coefficients. In non-self-adjoint
problems it is natural to ask which parts of the disordered spectrum
are approached by exact periodic spectral points.
For the Feinberg--Zee random hopping model~\cite{FeinbergZee}, the
complement of the periodic spectral closure has a rigid structure.
Each of its components consists entirely of spectral points or
entirely of resolvent points. In particular, periodic spectra
approximate the entire boundary of the disordered spectrum.

Let $X=\{-1,1\}^{\Z}$. For $b\in X$ define $A_b$ on $\ell^2(\Z)$ by
\begin{equation}\label{eq:operator}
  (A_bu)_j=u_{j+1}+b_ju_{j-1},\qquad j\in\Z.
\end{equation}
A sequence $b_*\in X$ is called \emph{pseudoergodic} if it contains
every finite sign word as a consecutive block. Fix such a sequence and
set
\begin{equation}\label{eq:sets}
  \Sigma=\sigma(A_{b_*}),\qquad
  P=\overline{\bigcup_{b\in X\,\mathrm{periodic}}\sigma(A_b)}.
\end{equation}
Here periodic means $b_{j+n}=b_j$ for all $j$ for some $n\ge 1$.
The spectrum $\Sigma$ is independent of the choice of $b_*$, as
recalled in Lemma~\ref{lem:lower-norm}. For independent, identically
distributed signs with both probabilities positive, each fixed word
occurs almost surely by considering disjoint blocks. Intersecting
these events over the countable set of words shows that $\Sigma$ is
the almost-sure spectrum.

\begin{theorem}\label{thm:main}
The inclusion $P\subseteq\Sigma$ holds. For every connected component
$U$ of $\C\setminus P$, either $U\subseteq\Sigma$ or
$U\subseteq\C\setminus\Sigma$. There is a unique unbounded component,
and it lies in $\C\setminus\Sigma$. In particular,
\begin{equation}\label{eq:conclusions}
  \partial\Sigma\subseteq P,\qquad
  \Sigma=\overline{\inte\Sigma}.
\end{equation}
\end{theorem}

Chandler-Wilde and Hagger~\cite[(1.4) and Theorem~4.6]{ChandlerWildeHagger}
established that the periodic spectral closure, denoted by $\Sigma_\pi$
in their work, is contained in $\Sigma$ and is the closure of its own
interior. The second identity in \eqref{eq:conclusions} resolves
Conjecture~2 of~\cite[Section~6]{ChandlerWildeHagger}. Full periodic
density, $\Sigma=P$, is Conjecture~1 of the same section and remains
open. Theorem~\ref{thm:main} makes it equivalent to finding a
resolvent point in every bounded component of $\C\setminus P$.

Chandler-Wilde, Chonchaiya and Lindner
\cite[Section~8]{ChandlerWildeChonchaiyaLindner} obtain convergent
spectral enclosures for this model from finite-matrix pseudospectra at
vanishing positive tolerances. Theorem~\ref{thm:main} gives an
approximation from within $\Sigma$ at its boundary using exact
spectral points of periodic operators. Hagger's density
theorem~\cite[Theorem~1]{Hagger} then yields a finite-matrix version,
stated in Corollary~\ref{cor:finite}.

The proof uses a uniform growth test for products of the two transfer
matrices. The growth rate is the logarithm of their lower spectral
radius, and its connection with the resolvent fits the
exponential-dichotomy framework described in
Section~\ref{sec:classical}. The direct argument gives an explicit
word-independent lower bound at a resolvent point and a linear
transfer-norm bound along arbitrarily long words at a spectral
point. On each component of $\C\setminus P$, Harnack's inequality
compares the normalized growth rates of \emph{all} words with the
same constant. This comparison preserves a positive infimum and
gives the component dichotomy.

\section{Lower norms and bounded solutions}\label{sec:local}

For a bounded operator $B$ on $\ell^2(\Z)$ write
$\nu(B)=\inf_{\lVert x\rVert_2=1}\lVert Bx\rVert_2$.

\begin{lemma}\label{lem:lower-norm}
For every $b\in X$ and $z\in\C$, the operator $A_b-zI$ is invertible
if and only if $\nu(A_b-zI)>0$. If $b_*$ is pseudoergodic, then
\begin{equation}\label{eq:lower-norm}
  \nu(A_b-zI)\ge \nu(A_{b_*}-zI).
\end{equation}
In particular, $\Sigma=\bigcup_{b\in X}\sigma(A_b)$.
\end{lemma}

\begin{proof}
Write $B_b=A_b-zI$. Choose signs $d_j$ by $d_0=1$ and
$d_j=b_jd_{j-1}$ for every $j$, using the recursion backwards for
negative indices. If $D$ denotes diagonal multiplication by $d_j$,
then
\[
  (DA_bDx)_j=b_{j+1}x_{j+1}+x_{j-1}=(A_b^*x)_j.
\]
Since $A_b$ has real entries, $D$ followed by coordinatewise complex
conjugation is an antiunitary involution that conjugates $B_b$ to
$B_b^*$. Thus $\nu(B_b)=\nu(B_b^*)$. If $\nu(B_b)>0$, the lower
bound makes $B_b$ injective with closed range. The range is dense
since its orthogonal complement is $\ker B_b^*=\{0\}$. This proves
invertibility and $\lVert B_b^{-1}\rVert =1/\nu(B_b)$. Conversely, a bounded
inverse gives a positive lower norm.

For a vector $x$ supported on $[a,d]\cap\Z$, copy the sign word
$b_{a-1},\ldots,b_{d+1}$ to a matching block in $b_*$. Translating
$x$ by the same shift translates its residual under $B_b$ to its
residual under $A_{b_*}-zI$, since both residuals vanish outside the
respective enlarged intervals. This proves the lower bound for
finitely supported vectors, and density gives \eqref{eq:lower-norm}.
In particular every $\sigma(A_b)$ is contained in $\Sigma$, and the
union contains $\sigma(A_{b_*})$.
\end{proof}

\begin{lemma}\label{lem:local}
If $z\in\sigma(A_b)$, there is a pointwise limit $c$ of translates of
$b$ and a bounded sequence $u$ with $\lVert u\rVert_\infty=|u_0|=1$ solving
$u_{j+1}+c_ju_{j-1}=zu_j$ for all $j\in\Z$.
\end{lemma}

\begin{proof}
For an integer $N\ge 2$ let $\chi_N(t)=\max(0,1-|t|/N)$ for
$t\in\Z$. Summing its squares and the squares of its first
differences gives
\begin{equation}\label{eq:tent}
  S_N=\sum_t\chi_N(t)^2=\frac{2N^2+1}{3N},\qquad
  D_N=\sum_t|\chi_N(t+1)-\chi_N(t)|^2=\frac{2}{N}.
\end{equation}
Indeed, the first sum is $1+2N^{-2}\sum_{s=1}^{N-1}s^2$ and the
second has $2N$ nonzero terms, each of size $N^{-2}$. For $x\ne 0$
in $\ell^2(\Z)$ set $x^{(k)}_j=\chi_N(j-k)x_j$. Then
$\sum_k\lVert x^{(k)}\rVert_2^2=S_N\lVert x\rVert_2^2$. Writing
$\chi_{N,k}(j)=\chi_N(j-k)$ and $B_b=A_b-zI$, we have
\begin{align*}
  (B_b x^{(k)})_j-\chi_{N,k}(j)(B_bx)_j
    &=\big(\chi_{N,k}(j+1)-\chi_{N,k}(j)\big)x_{j+1}\\
    &\quad+b_j\big(\chi_{N,k}(j-1)-\chi_{N,k}(j)\big)x_{j-1}.
\end{align*}
Each term on the right has norm $\sqrt{D_N}\lVert x\rVert_2$ in the
variables $(j,k)$. The triangle inequality gives
\[
  \Big(\sum_k\lVert B_bx^{(k)}\rVert_2^2\Big)^{1/2}
  \le \sqrt{S_N}\lVert B_bx\rVert_2+2\sqrt{D_N}\lVert x\rVert_2.
\]
Comparing with $\sum_k\lVert x^{(k)}\rVert_2^2$, at least one nonzero cutoff
$y=x^{(k)}$ has residual quotient at most
$\lVert B_bx\rVert_2/\lVert x\rVert_2+2\sqrt{D_N/S_N}$.

By Lemma~\ref{lem:lower-norm}, $\nu(B_b)=0$, so choose $x$ with
quotient at most $1/N$ and let $y_N$ be the resulting cutoff. Its
support has at most $2N-1$ sites and $D_N/S_N\le 3/N^2$. If $p_N$
is a site of maximal modulus of $y_N$, set $c^{(N)}_j=b_{p_N+j}$
and $u^{(N)}_j=(y_N)_{p_N+j}/\lVert y_N\rVert_\infty$. Then
\begin{equation}\label{eq:localized}
  \lVert (A_{c^{(N)}}-zI)u^{(N)}\rVert_\infty
    \le (1+2\sqrt{3})\frac{\sqrt{2N-1}}{N}.
\end{equation}
This follows from $\lVert y_N\rVert_2\le\sqrt{2N-1}\lVert y_N\rVert_\infty$ and the
$\ell^2$ residual bound. The signs and the normalized coordinates
range in a two-point set and the closed unit disk, respectively.
A diagonal subsequence converges at each integer site to a pair
$(c,u)$. Its limit has $|u_0|=1$ and $|u_j|\le 1$ for every $j$.
Passing to the limit coordinatewise in \eqref{eq:localized} gives
the recurrence.
\end{proof}

\section{Transfer growth and the resolvent}\label{sec:growth}

For $s\in\{-1,1\}$ and a nonempty word $w=(w_1,\ldots,w_n)$ set
\begin{equation}\label{eq:transfer}
  T_s(z)=\begin{pmatrix}z&-s\\1&0\end{pmatrix},\qquad
  M_w(z)=T_{w_n}(z)\cdots T_{w_1}(z).
\end{equation}
Then $|\det M_w(z)|=1$. With $\rho$ denoting spectral radius and
the matrix norm induced by the Euclidean norm, define
\begin{equation}\label{eq:rates}
  h_w(z)=\frac{\log\rho(M_w(z))}{|w|},\qquad
  g(z)=\inf_{w\ne\varnothing}h_w(z).
\end{equation}
Both are nonnegative. To see the relation to the lower spectral
radius~\cite[(1.1)]{BochiMorris}, set
$a_n=\min_{|w|=n}\lVert M_w(z)\rVert$. Concatenation gives
$a_{n+k}\le a_na_k$, so $r=\lim_n a_n^{1/n}=\inf_n a_n^{1/n}$
exists. Since $\rho(M_w)\le\lVert M_w\rVert$, we have $e^{g(z)}\le r$.
For any fixed $w$, raising $M_w$ to the $k$th power gives
$r\le\lVert M_w^k\rVert^{1/(k|w|)}$. Gelfand's formula as $k\to\infty$
gives $r\le\rho(M_w)^{1/|w|}$, so $r=e^{g(z)}$.

\begin{lemma}\label{lem:linear}
Suppose a bounded nonzero $u$ satisfies $A_cu=zu$ coordinatewise
for some $c\in X$. There are arbitrarily long
intervals $[j,k)\cap\Z$ along which
$\lVert M_{(c_j,\ldots,c_{k-1})}(z)\rVert \le C(k-j)$ for a constant $C$
independent of the intervals.
\end{lemma}

\begin{proof}
Put $v_j=(u_j,u_{j-1})^\top$ and $r_j=\lVert v_j\rVert_2$. Then
$v_{j+1}=T_{c_j}(z)v_j$. All $r_j$ are positive by invertibility.
Choose $L\ge 1$ bounding the norms of $T_{\pm1}(z)$ and their
inverses. Thus $L^{-1}\le r_{j+1}/r_j\le L$. In orthonormal bases
whose first vectors are $v_j/r_j$ and $v_{j+1}/r_{j+1}$, the step
has upper triangular matrix $U_j$ with diagonal entries
$a_j=r_{j+1}/r_j$ and $d_j$, and upper-right entry $e_j$. The
determinant and norm give $|d_j|=a_j^{-1}$ and $|e_j|\le L$.

The upper-right entry of $U_{k-1}\cdots U_j$ is
\[
  \sum_{i=j}^{k-1}
       \Big(\prod_{m=i+1}^{k-1}a_m\Big)e_i
       \Big(\prod_{m=j}^{i-1}d_m\Big),
\]
where empty products equal $1$. Left multiplication by $U_k$
multiplies the displayed sum by $a_k$ and adds
$e_k\prod_{m=j}^{k-1}d_m$, proving the formula by induction.
The diagonal products have moduli $r_k/r_j$ and $r_j/r_k$.
Telescoping the ratios and using the sum of the absolute entries
as a norm bound gives
\begin{equation}\label{eq:triangular}
  \lVert M_{(c_j,\ldots,c_{k-1})}(z)\rVert 
    \le \frac{r_k}{r_j}+\frac{r_j}{r_k}
       +Lr_jr_k\sum_{i=j}^{k-1}\frac{1}{r_ir_{i+1}}.
\end{equation}

If the radii are bounded below by $a>0$ on either half-line with
endpoint $0$, take arbitrarily long intervals whose two endpoints
lie in that half-line. With $R=\sup_i r_i<\infty$, the right side
is at most $2R/a+L(R/a)^2(k-j)$. Otherwise take
$0<\varepsilon<r_0$ and choose the nearest $j<0$ and $k>0$ with
$r_j,r_k\le\varepsilon$. All interior radii exceed
$\varepsilon$. The adjacent-step bounds give
$r_j,r_k\ge\varepsilon/L$. Thus each ratio in
\eqref{eq:triangular} is at most $L$ and each summand, including
the prefactor, is at most $L^3$. As $\varepsilon$ decreases to
zero, $k-j$ tends to infinity because the radii have positive
minimum on every finite interval. These bounds prove the claim.
\end{proof}

\begin{proposition}\label{prop:growth}
One has $g(z)=0$ on $\Sigma$. If $z\notin\Sigma$, put
$m=\nu(A_{b_*}-zI)$. For every nonempty $w$,
\begin{equation}\label{eq:uniform}
  h_w(z)>\log(1+m/4),\qquad g(z)\ge\log(1+m/4)>0.
\end{equation}
Also, if $M_w(z)$ has an eigenvalue of modulus one then
$z\in\sigma(A_c)$ for the periodic extension $c$ of $w$.
\end{proposition}

\begin{proof}
At $z\in\Sigma$, apply Lemma~\ref{lem:local} to $b_*$ and then
Lemma~\ref{lem:linear}. Along the resulting words of lengths $n$
tending to infinity, $0\le h_w(z)\le n^{-1}\log(Cn)$, so $g(z)=0$.

Fix a word $w$ of length $n$ and let $c$ be its periodic extension
with $c_j=w_j$ for $1\le j\le n$. Let $\mu$ be an eigenvalue of
$M_w(z)$ and start the transfer recurrence with a nonzero
eigenvector at index $1$. The recurrence defines states
$v_j=(u_j,u_{j-1})^\top$ at all integer sites. Since
$v_{1+n}=\mu v_1$, periodicity and uniqueness of the recurrence
give $u_{j+n}=\mu u_j$ for every $j$. For
$\alpha=n^{-1}\log|\mu|$, put $f_j=e^{-\alpha j}u_j$ and define
\begin{equation}\label{eq:tilt}
  (A_{c,\alpha}x)_j=e^\alpha x_{j+1}+e^{-\alpha}c_jx_{j-1}.
\end{equation}
Then $A_{c,\alpha}f=zf$ coordinatewise and $|f_j|$ is periodic.
For an integer $H\ge 1$, let $\chi$ indicate the sites $1$ through
$Hn$ and set $y_j=\chi(j)f_j$. The mass in one period is
$S=\sum_{j=1}^n|f_j|^2>0$, so $\lVert y\rVert_2^2=HS$.
The residual comes from the two differences
$\chi(j+1)-\chi(j)$ and $\chi(j-1)-\chi(j)$. Each is supported
at two sites and has modulus one there, so
\begin{equation}\label{eq:edges}
  \lVert (A_{c,\alpha}-zI)y\rVert_2
      \le\sqrt{2}(e^\alpha+e^{-\alpha})\lVert f\rVert_\infty.
\end{equation}
Dividing by $\sqrt{HS}$ and sending $H$ to infinity gives
$\nu(A_{c,\alpha}-zI)=0$. When $|\mu|=1$, we have $\alpha=0$,
so $A_c-zI$ cannot be invertible.

Now let $z\notin\Sigma$ and choose $|\mu|=\rho(M_w(z))$, so that
$\alpha=h_w(z)\ge 0$. Lemma~\ref{lem:lower-norm} gives
$\nu(A_c-zI)\ge m>0$. Both shifts in \eqref{eq:tilt}, with the
signs included in the second one, have norm one. Thus
\begin{align*}
  \lVert A_{c,\alpha}-A_c\rVert 
  &\le e^\alpha-e^{-\alpha}\\
  &=(e^\alpha-1)(1+e^{-\alpha}).
\end{align*}
If $\alpha\le\log(1+m/4)$, the norm is at most $m/2$.
The triangle inequality would then give
$\nu(A_{c,\alpha}-zI)\ge m/2$, contrary to \eqref{eq:edges}.
This proves the strict wordwise bound and hence \eqref{eq:uniform}.
\end{proof}

\subsection{The exponential-dichotomy criterion}\label{sec:classical}

The qualitative criterion $z\notin\Sigma$ if and only if $g(z)>0$
also follows from the established connection between invertibility
and exponential dichotomy. To see the reduction, write the first-order
operator on $\ell^2(\Z,\C^2)$ as
\[
  \mathcal D_z(x,y)_j
    =\big(x_{j+1}-zx_j+b_{*,j}y_j,\ y_{j+1}-x_j\big).
\]
For an output $(f,k)$, the second row sets $y_j=x_{j-1}+k_{j-1}$,
and the first reduces to
$(A_{b_*}-zI)x=f-(b_{*,j}k_{j-1})_{j\in\Z}$.
Thus invertibility of $\mathcal D_z$ is equivalent to that of
$A_{b_*}-zI$. The exponential-dichotomy theorem for difference
operators~\cite[Theorem~2]{BaskakovDuplischeva} identifies the former
with an exponential dichotomy for the transfer sequence.
Absolute determinant one rules out a two-dimensional stable or
unstable subspace, since contraction of all vectors in either
time direction would force the corresponding product determinants
to approach zero. Backward contraction on the unstable line then
gives uniform forward expansion on that line.

If the products along $b_*$ have norms at least $C_0\lambda^n$
for length $n$, with $C_0>0$ and $\lambda>1$, then the occurrence
of $w^k$ in $b_*$ gives $\lVert M_w(z)^k\rVert \ge C_0\lambda^{k|w|}$.
Gelfand's formula yields $h_w(z)\ge\log\lambda$ uniformly in
$w$. Conversely, $g(z)>0$ gives the uniform lower bound
$\lVert M_w(z)\rVert \ge e^{|w|g(z)}$. On the compact full shift $X$ this is a
uniform growth bound for the transfer cocycle, after multiplying
each determinant-minus-one step by $\mathrm{i}$ to put it in
$\mathrm{SL}(2,\C)$. This normalization preserves product norms.
The inverse of a two-dimensional product of absolute determinant
one has the same norm, so the bound holds in both time directions.
Theorem~1.2 of~\cite{DamanikFillmanLukicYessen} supplies a uniformly
transverse exponential splitting. Restricted to the orbit of $b_*$
it gives an exponential dichotomy for the original sequence,
since the scalar normalization preserves the two lines and the
contraction estimates. The difference-operator criterion gives
invertibility. Proposition~\ref{prop:growth} also gives a growth
bound in terms of the resolvent lower norm.

\section{Propagation on complementary components}\label{sec:components}

\begin{lemma}\label{lem:harnack}
Let $U$ be a component of $\C\setminus P$, $p\in U$, and
$K\subset U$ be nonempty and compact. There exists $C_{p,K}\ge 1$
such that, for every nonempty word $w$ and $q\in K$,
\begin{equation}\label{eq:harnack}
  C_{p,K}^{-1} h_w(p)\le h_w(q)\le C_{p,K} h_w(p).
\end{equation}
\end{lemma}

\begin{proof}
For $z\in U$, Proposition~\ref{prop:growth} excludes
unit-modulus eigenvalues of $M_w(z)$. Absolute determinant one
then gives one simple eigenvalue $\mu_w(z)$ of modulus greater
than one and one of modulus less than one. The characteristic
polynomial has holomorphic coefficients, so simplicity gives a
local holomorphic eigenvalue at each point of $U$. The expanding
eigenvalue is unique, and thus these local choices agree on
overlaps. It follows that $h_w=|w|^{-1}\log|\mu_w|$ is positive and
harmonic on $U$.

For any positive harmonic function $h$ on $U$, take
$\overline{B(v,2r)}\subset U$ and $|q-v|\le r/2$. The disk inclusions
$B(v,r/2)\subseteq B(q,r)\subseteq B(v,2r)$, positivity, and the
area mean-value property give $h(v)/4\le h(q)\le 4h(v)$.
The open connected set $U$ is polygonally connected. On a
polygonal path from $p$ to $q$ choose $r>0$ so that the closed
disks of radius $2r$ centered on the path are contained in $U$.
Subdivide the path into finitely many steps of length at most
$r/2$ and multiply the disk bounds. One further step gives the
same comparison, up to a factor of four, on a neighborhood of
$q$. A finite subcover of $K$ yields a constant depending only
on $p$, $K$, and $U$. Applying the comparison to $h_w$ proves
\eqref{eq:harnack} with a constant independent of $w$ and its
length.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:lower-norm} and closedness of $\Sigma$,
$P\subseteq\Sigma$. If a component $U$ of $\C\setminus P$ contains
a point $p\notin\Sigma$, Proposition~\ref{prop:growth} gives
$g(p)>0$. For any $q\in U$, taking the infimum over $w$ in the
lower bound of \eqref{eq:harnack} with $K=\{q\}$ gives
$g(q)\ge C_{p,\{q\}}^{-1}g(p)>0$. The proposition then puts $q$
in the resolvent. If $U$ contains no resolvent point, it is
contained in $\Sigma$.

Since $\lVert A_b\rVert \le 2$ for every $b$, the connected region
$\{z\in\C\mid |z|>2\}$ lies in the resolvent and hence in one component
of $\C\setminus P$. Every unbounded component meets that region,
which proves uniqueness and identifies the unbounded component.
For $z\in\Sigma\setminus P$, its component of $\C\setminus P$
is open and lies in $\Sigma$, so $z\in\inte\Sigma$. This proves
$\partial\Sigma\subseteq P$.

The operators and periodic sequences in
\cite[(1.1) and (1.4)]{ChandlerWildeHagger} are those of
\eqref{eq:operator} and \eqref{eq:sets}, so their $\Sigma_\pi$
equals $P$. By~\cite[Theorem~4.6]{ChandlerWildeHagger},
$P=\overline{\inte P}$. Since $\inte P\subseteq\inte\Sigma$ and
$\Sigma\setminus P\subseteq\inte\Sigma$, we have
$\Sigma\subseteq\overline{\inte\Sigma}$. The reverse inclusion
follows from closedness.
\end{proof}

\begin{corollary}\label{cor:finite}
Every point of $\partial\Sigma$ is a limit of eigenvalues of
finite tridiagonal matrices with zero diagonal, all superdiagonal
entries equal to $1$, and subdiagonal entries in $\{-1,1\}$.
\end{corollary}

\begin{proof}
Hagger~\cite[Theorem~1]{Hagger} identifies the closure of the union
of these finite-matrix eigenvalues with $P$. In his formulation
both off-diagonals may carry signs. If the superdiagonal
signs are $t_j$, conjugation by a diagonal sign matrix with
$d_1=1$ and $d_{j+1}=d_jt_j$ makes the superdiagonal identically
one and preserves the sign constraint on the subdiagonal. The
conclusion follows from $\partial\Sigma\subseteq P$.
\end{proof}

\section*{Data and code availability}
This preprint presents a theoretical mathematical proof; no external empirical datasets were generated or analyzed.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}